\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Extremal Graph Theory: Handshaking Lemma, Mantel's Theorem, Turan's Theorem via Zykov Symmetrization, and Clique-Free Edge Bounds in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{TuranExtremal.lean}, namespace \texttt{ExtremalGraphTheory}) covering foundational results in extremal graph theory over finite vertex sets $\mathrm{Fin}\,n$. Starting from custom finite-sum infrastructure and a pure natural-number Cauchy--Schwarz inequality, we machine-check: (i) simple undirected finite graphs, vertex degrees, edge counts, the Handshaking Lemma ($\sum_v \deg(v) = 2|E(G)|$), and the evenness of the number of odd-degree vertices; (ii) cliques, clique-freeness, a sorting-based characterization from injective pairwise-adjacent maps, complete $r$-partite graphs, the Turan graph $T(n,r)$ defined by residue class modulo $r$, its $K_{r+1}$-freeness via the pigeonhole principle, its exact edge identity and closed-form edge count, and the weak numeric bound $2r|E(T(n,r))| \le (r-1)n^2$; (iii) Mantel's theorem ($4|E(G)| \le n^2$ for every triangle-free graph) with tightness attained by $T(n,2)$; and (iv) Turan's theorem in exact ($|E(G)| \le |E(T(n,r))|$), closed-form formula, weak numeric ($2r|E(G)| \le (r-1)n^2$), and extremality forms, proved via Zykov symmetrization in the Aigner--Ziegler style followed by greedy partition extraction and variance-decreasing class balancing. All 28 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
Extremal graph theory investigates the maximum or minimum possible value of a graph parameter under a forbidden-substructure constraint. Its two classical cornerstones are Mantel's theorem (1907) \cite{mantel1907}, bounding the edge count of triangle-free graphs by $\lfloor n^2/4 \rfloor$, and Turan's theorem (1941) \cite{turan1941}, generalizing this bound to all $K_{r+1}$-free graphs and identifying the balanced complete $r$-partite Turan graph $T(n,r)$ as extremal. Among the many known proofs of Turan's theorem, Zykov's symmetrization method (1949) \cite{zykov1949,aigner2018} is particularly transparent: repeatedly cloning a non-adjacent vertex preserves $K_{r+1}$-freeness while strictly increasing the edge count whenever the graph fails to be complete multipartite.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{TuranExtremal.lean}, namespace \texttt{ExtremalGraphTheory}) with zero Mathlib or external package dependencies. Every theorem is verified directly by the Lean~4.37.1 kernel; the verbatim verification output and \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Finite Sums, Cauchy--Schwarz, and Simple Graphs}

We define finite summation $\mathrm{finSum} : (\mathrm{Fin}\,n \to \mathbb{N}) \to \mathbb{N}$ recursively on $n$ and establish congruence, linearity, monotonicity, double-sum commutation (\texttt{finSum\_comm}), indicator evaluation (\texttt{finSum\_indicator}), single-entry update identities (\texttt{finSum\_update}), and reduction modulo~$2$ (\texttt{finSum\_mod\_two}).

\begin{lemma}[Discrete Cauchy--Schwarz Inequality]
For every $n \in \mathbb{N}$ and every function $f : \mathrm{Fin}\,n \to \mathbb{N}$,
\[
\Bigl(\sum_{i \in \mathrm{Fin}\,n} f(i)\Bigr)^2 \;\le\; n \sum_{i \in \mathrm{Fin}\,n} f(i)^2
\qquad (\texttt{finSum\_cauchy\_schwarz}).
\]
\end{lemma}
\begin{proof}
We first prove $2ab \le a^2 + b^2$ in $\mathbb{N}$ (\texttt{two\_mul\_le\_sq\_add\_sq}) by splitting on $a \le b$ or $b \le a$ and expanding $(a+d)^2$ with natural-number arithmetic. Summing this inequality over all $(i,j) \in \mathrm{Fin}\,n \times \mathrm{Fin}\,n$ gives
\[
2\Bigl(\sum_{i} f(i)\Bigr)^2
= \sum_{i}\sum_{j} 2 f(i) f(j)
\le \sum_{i}\sum_{j} \bigl(f(i)^2 + f(j)^2\bigr)
= 2n \sum_{i} f(i)^2,
\]
and canceling the factor of~$2$ yields the result.
\end{proof}

\begin{definition}[Simple Finite Graphs, Degrees, and Edge Counts]
A \emph{simple graph} on $n$ vertices (\texttt{SimpleGraph n}) consists of an adjacency predicate $\mathrm{adj} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathsf{Bool}$ that is symmetric ($\mathrm{adj}(u,v) = \mathrm{adj}(v,u)$) and loopless ($\mathrm{adj}(v,v) = \mathsf{false}$). For $G : \mathrm{SimpleGraph}\,n$ we define
\[
\deg_G(v) = \sum_{u \in \mathrm{Fin}\,n} [\mathrm{adj}_G(v,u)],
\qquad
|E(G)| = \sum_{u \in \mathrm{Fin}\,n} \sum_{v \in \mathrm{Fin}\,n} [u < v \wedge \mathrm{adj}_G(u,v)],
\]
and $\mathrm{oddDegCount}(G) = \sum_{v \in \mathrm{Fin}\,n} [\deg_G(v) \bmod 2 = 1]$.
\end{definition}

Defining $|E(G)|$ by summing over ordered pairs with $u < v$ avoids division by~$2$ in the definition and makes both the Handshaking Lemma and edge-count updates exact equations in~$\mathbb{N}$.

\begin{theorem}[Handshaking Lemma and Odd-Degree Parity]
For every $G : \mathrm{SimpleGraph}\,n$:
\begin{enumerate}
\item $\sum_{v \in \mathrm{Fin}\,n} \deg_G(v) = 2|E(G)|$ (\texttt{SimpleGraph.handshaking}).
\item $\mathrm{oddDegCount}(G) \bmod 2 = 0$ (\texttt{SimpleGraph.even\_odd\_degree\_count}).
\item $2|E(G)| \le n(n-1)$ (\texttt{SimpleGraph.two\_mul\_edgeCount\_le}), with equality for the complete graph $K_n$ (\texttt{SimpleGraph.two\_mul\_edgeCount\_completeGraph}).
\end{enumerate}
\end{theorem}
\begin{proof}
Because $G$ is loopless, each indicator $[\mathrm{adj}_G(u,v)]$ decomposes as $[u < v \wedge \mathrm{adj}_G(u,v)] + [v < u \wedge \mathrm{adj}_G(u,v)]$. Summing over $u$ and $v$, swapping the order of summation in the second term via \texttt{finSum\_comm}, and applying symmetry shows both halves equal $|E(G)|$, proving~(1). For~(2), $\mathrm{oddDegCount}(G) = \sum_v (\deg_G(v) \bmod 2) \equiv \sum_v \deg_G(v) = 2|E(G)| \equiv 0 \pmod{2}$. For~(3), looplessness gives $\deg_G(v) + 1 \le n$ for every $v$ (\texttt{deg\_le\_pred}), with equality in $K_n$, and summing over $v$ applies~(1).
\end{proof}

\section{Cliques, Complete $r$-Partite Graphs, and the Turan Graph}

We formalize the pigeonhole principle \texttt{pigeonhole} by induction on $n$: any map $f : \mathrm{Fin}(n+1) \to \mathrm{Fin}\,n$ satisfies $f(i) = f(j)$ for some $i \neq j$.

\begin{definition}[Cliques and Clique-Freeness]
A graph $G : \mathrm{SimpleGraph}\,n$ \emph{contains a $k$-clique} (\texttt{HasClique G k}) if there exists a strictly increasing map $f : \mathrm{Fin}\,k \to \mathrm{Fin}\,n$ such that $\mathrm{adj}_G(f(i), f(j)) = \mathsf{true}$ for all $i \neq j$. It is \emph{$K_k$-free} (\texttt{CliqueFree G k}) if $\neg\,\mathrm{HasClique}\,G\,k$.
\end{definition}

Because constructions such as cloning or greedy representative selection naturally produce unsorted lists or injective maps of pairwise adjacent vertices, we implement insertion sort on $\mathrm{List}\,(\mathrm{Fin}\,n)$ (\texttt{sortFin}), prove it preserves membership, length, and \texttt{Nodup} while producing a strictly increasing list, and derive \texttt{hasClique\_of\_list} and \texttt{hasClique\_of\_inj}. As a direct consequence, \texttt{triangleFree\_iff} characterizes $K_3$-freeness as the absence of any triple $u, v, w$ with $\mathrm{adj}(u,v) = \mathrm{adj}(v,w) = \mathrm{adj}(u,w) = \mathsf{true}$.

\begin{definition}[Complete $r$-Partite Graphs and the Turan Graph]
Given a coloring $p : \mathrm{Fin}\,n \to \mathrm{Fin}\,r$, the complete $r$-partite graph \texttt{completePartite p} sets $\mathrm{adj}(u,v) = \mathrm{decide}(p(u) \neq p(v))$. Its color-class sizes are $s_c(p) = \sum_{v} [p(v) = c]$ (\texttt{classSize}). The \emph{Turan graph} $T(n,r)$ (\texttt{turanGraph n r}) sets $\mathrm{adj}(u,v) = \mathrm{decide}(u \bmod r \neq v \bmod r)$, agreeing with \texttt{completePartite} for the remainder coloring \texttt{turanPart n r hr} whenever $r \ge 1$.
\end{definition}

\begin{proposition}[Properties of Complete $r$-Partite and Turan Graphs]
Let $n, r \in \mathbb{N}$ and let $q = \lfloor n/r \rfloor$, $m = n \bmod r$ for $r \ge 1$.
\begin{enumerate}
\item For any coloring $p : \mathrm{Fin}\,n \to \mathrm{Fin}\,r$, \texttt{completePartite p} is $K_{r+1}$-free (\texttt{completePartite\_cliqueFree}), satisfies $\sum_c s_c(p) = n$, and satisfies the exact edge identity
\[
2|E(\mathrm{completePartite}\,p)| + \sum_{c \in \mathrm{Fin}\,r} s_c(p)^2 = n^2
\qquad (\texttt{completePartite\_edge\_identity}).
\]
\item $T(n,r)$ is $K_{r+1}$-free (\texttt{turanGraph\_cliqueFree}), its class sizes equal $q+1$ for $c < m$ and $q$ otherwise (\texttt{classSize\_turanPart}), and its edge count satisfies both
\[
2|E(T(n,r))| + m(q+1)^2 + (r-m)q^2 = n^2
\qquad (\texttt{turanGraph\_edge\_identity})
\]
and the closed-form equality $|E(T(n,r))| = \mathrm{turanEdgeCount}(n,r) = \bigl(n^2 - m(q+1)^2 - (r-m)q^2\bigr)/2$ (\texttt{edgeCount\_turanGraph\_eq}).
\item $2r|E(T(n,r))| \le (r-1)n^2$ (\texttt{turanGraph\_weak\_bound}).
\end{enumerate}
\end{proposition}
\begin{proof}
Part~(1) follows for $K_{r+1}$-freeness directly from \texttt{pigeonhole} applied to $i \mapsto p(f(i))$. For the edge identity, every vertex $v$ satisfies $\deg(v) + s_{p(v)}(p) = n$; summing over $v \in \mathrm{Fin}\,n$, applying the Handshaking Lemma, and grouping $s_{p(v)}(p)$ by color class yields $\sum_v s_{p(v)}(p) = \sum_c s_c(p)^2$. Part~(2) follows by induction on $n$ for \texttt{classSize\_turanPart} and on $r$ for \texttt{sum\_turanPartSize\_sq}, then substituting into~(1). Part~(3) multiplies the edge identity by $r$ and applies \texttt{finSum\_cauchy\_schwarz} to the class sizes: $n^2 = (\sum_c s_c)^2 \le r \sum_c s_c^2$, yielding $2r|E(T(n,r))| + n^2 \le r n^2$.
\end{proof}

\section{Mantel's Theorem and Tightness}

We first prove Mantel's theorem directly using the Handshaking Lemma and Cauchy--Schwarz, matching the classical elementary argument.

\begin{theorem}[Mantel's Theorem \cite{mantel1907}]
Every triangle-free simple graph $G$ on $n$ vertices satisfies $4|E(G)| \le n^2$ (\texttt{SimpleGraph.mantel\_theorem}). Moreover, $T(n,2)$ is triangle-free and achieves $|E(T(n,2))| = \lfloor n^2/4 \rfloor$ (\texttt{SimpleGraph.mantel\_tight}).
\end{theorem}
\begin{proof}
By \texttt{triangleFree\_iff}, adjacent vertices $u, v$ in $G$ have no common neighbor, so $\deg_G(u) + \deg_G(v) \le n$ (\texttt{deg\_add\_deg\_le\_of\_triangleFree}). Summing over all ordered adjacent pairs $(u,v)$ yields
\[
2 \sum_{u \in \mathrm{Fin}\,n} \deg_G(u)^2
= \sum_{u,v} [\mathrm{adj}_G(u,v)](\deg_G(u) + \deg_G(v))
\le \sum_{u,v} [\mathrm{adj}_G(u,v)]\,n
= 2|E(G)|\,n.
\]
Canceling $2$ gives $\sum_u \deg_G(u)^2 \le |E(G)|\,n$. Combining this with \texttt{finSum\_cauchy\_schwarz} and \texttt{handshaking} gives
\[
4|E(G)|^2 = \Bigl(\sum_u \deg_G(u)\Bigr)^2 \le n \sum_u \deg_G(u)^2 \le n^2 |E(G)|.
\]
If $|E(G)| = 0$ the bound is trivial; otherwise canceling $|E(G)|$ gives $4|E(G)| \le n^2$. Tightness for $T(n,2)$ follows from \texttt{turanGraph\_edge\_identity} by splitting on the parity of $n$.
\end{proof}

\section{Turan's Theorem via Zykov Symmetrization}

Following Zykov \cite{zykov1949} and Aigner--Ziegler \cite{aigner2018}, we reduce an arbitrary $K_{r+1}$-free graph to a complete multipartite graph by vertex cloning, then optimize the partition sizes.

\begin{definition}[Zykov Cloning and Complete Multipartite Graphs]
For $G : \mathrm{SimpleGraph}\,n$ and vertices $u, v \in \mathrm{Fin}\,n$, define \texttt{zykovClone G u v} by replacing the neighborhood of $u$ with that of $v$ (with no self-loop at $u$) while leaving all edges not incident to $u$ unchanged. We call $G$ \emph{complete multipartite} (\texttt{IsCompleteMultipartite G}) if non-adjacency is transitive:
\[
\forall u, v, w \in \mathrm{Fin}\,n,\quad
\mathrm{adj}_G(u,v) = \mathsf{false} \wedge \mathrm{adj}_G(v,w) = \mathsf{false}
\implies \mathrm{adj}_G(u,w) = \mathsf{false}.
\]
\end{definition}

\begin{lemma}[Cloning Invariants and the Zykov Step]
Let $G : \mathrm{SimpleGraph}\,n$ and $u, v \in \mathrm{Fin}\,n$.
\begin{enumerate}
\item If $G$ is $K_k$-free, then so is \texttt{zykovClone G u v} (\texttt{zykovClone\_cliqueFree}).
\item If $\mathrm{adj}_G(u,v) = \mathsf{false}$, then $|E(\mathrm{zykovClone}\,G\,u\,v)| + \deg_G(u) = |E(G)| + \deg_G(v)$ (\texttt{edgeCount\_zykovClone}).
\item If $G$ is $K_k$-free and not complete multipartite, there exists a $K_k$-free graph $G'$ on $\mathrm{Fin}\,n$ with $|E(G)| < |E(G')|$ (\texttt{zykov\_step}).
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), if $u = v$ then cloning is the identity. Otherwise, suppose $f : \mathrm{Fin}\,k \to \mathrm{Fin}\,n$ forms a $k$-clique in $G' = \mathrm{zykovClone}\,G\,u\,v$. If $u$ is not in the image of $f$, then $f$ is already a $k$-clique in $G$. If $f(i_0) = u$, then $v$ cannot lie in the image of $f$ because $\mathrm{adj}_{G'}(u,v) = \mathsf{false}$; replacing $u$ with $v$ yields an injective pairwise-adjacent map in $G$, giving a $k$-clique by \texttt{hasClique\_of\_inj}, a contradiction.

For~(2), non-adjacency gives $\deg_{G'}(u) = \deg_G(v)$, while for every $x \neq u$ we have $\deg_{G'}(x) + [\mathrm{adj}_G(x,u)] = \deg_G(x) + [\mathrm{adj}_G(x,v)]$. Summing over $x \in \mathrm{Fin}\,n$, applying \texttt{handshaking}, and canceling $2$ proves the balance identity.

For~(3), since $G$ is not complete multipartite, there exist $u, v, w$ with $\mathrm{adj}_G(u,v) = \mathrm{adj}_G(v,w) = \mathsf{false}$ and $\mathrm{adj}_G(u,w) = \mathsf{true}$; looplessness forces $u, v, w$ to be pairwise distinct.
\begin{itemize}
\item If $\deg_G(v) < \deg_G(u)$, let $G' = \mathrm{zykovClone}\,G\,v\,u$; by~(2), $|E(G')| > |E(G)|$.
\item Else if $\deg_G(v) < \deg_G(w)$, let $G' = \mathrm{zykovClone}\,G\,v\,w$; again $|E(G')| > |E(G)|$.
\item Else $\deg_G(u) \le \deg_G(v)$ and $\deg_G(w) \le \deg_G(v)$. Set $G_1 = \mathrm{zykovClone}\,G\,u\,v$ and $G_2 = \mathrm{zykovClone}\,G_1\,w\,v$. Cloning $v$ onto $u$ removes the edge $uw$ while leaving $\deg_{G_1}(v) = \deg_G(v)$, so $\deg_{G_1}(w) + 1 = \deg_G(w)$ and $\mathrm{adj}_{G_1}(w,v) = \mathsf{false}$. Applying~(2) twice gives
\[
|E(G_2)| + \deg_G(u) + \deg_G(w) = |E(G)| + 2\deg_G(v) + 1,
\]
whence $|E(G_2)| \ge |E(G)| + 1$.
\end{itemize}
In all three cases $G'$ remains $K_k$-free by~(1).
\end{proof}

Since $|E(G)| \le n^2$ (\texttt{edgeCount\_le\_sq}), induction on the fuel $n^2 - |E(G)|$ yields \texttt{zykov\_symmetrization}: every $K_k$-free graph $G$ admits a complete multipartite $K_k$-free graph $H$ with $|E(G)| \le |E(H)|$.

\begin{lemma}[Partition Extraction and Balancing]
Let $n, r \in \mathbb{N}$ with $r \ge 1$.
\begin{enumerate}
\item Every complete multipartite $K_{r+1}$-free graph $H$ on $\mathrm{Fin}\,n$ equals \texttt{completePartite p} for some $p : \mathrm{Fin}\,n \to \mathrm{Fin}\,r$ (\texttt{completeMultipartite\_to\_partition}).
\item For every coloring $p : \mathrm{Fin}\,n \to \mathrm{Fin}\,r$, there exists a \emph{balanced} coloring $p' : \mathrm{Fin}\,n \to \mathrm{Fin}\,r$ satisfying $s_i(p') \le s_j(p') + 1$ for all $i, j$ and $\sum_c s_c(p')^2 \le \sum_c s_c(p)^2$ (\texttt{turan\_balance\_partition}).
\item Any vector $s : \mathrm{Fin}\,r \to \mathbb{N}$ with $\sum_c s_c = n$ and $s_i \le s_j + 1$ for all $i, j$ satisfies $\sum_c s_c^2 = \sum_c \mathrm{turanPartSize}(n,r,c)^2$ (\texttt{balanced\_sum\_sq\_eq}).
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), \texttt{buildReps} greedily constructs a duplicate-free, pairwise-adjacent list of representatives such that every vertex is non-adjacent to some representative. By \texttt{hasClique\_of\_list} and $K_{r+1}$-freeness, the list has length at most $r$. Assigning each vertex to a non-adjacent representative's index (via \texttt{Classical.choose}) defines $p : \mathrm{Fin}\,n \to \mathrm{Fin}\,r$; transitivity of non-adjacency ensures $H = \mathrm{completePartite}\,p$.

For~(2), whenever $s_i(p) + 2 \le s_j(p)$, moving a single vertex from class $j$ to class $i$ changes $\sum_c s_c^2$ by $(s_i + 1)^2 + (s_j - 1)^2 - s_i^2 - s_j^2 = 2(s_i - s_j + 1) < 0$ (\texttt{rebalance\_step}). Induction on $\sum_c s_c(p)^2$ therefore reaches a balanced partition without increasing $\sum_c s_c^2$.

For~(3), let $a = \min_c s_c$ (achieved at some $i_0 \in \mathrm{Fin}\,r$, \texttt{exists\_min\_fin}). Balancedness forces $s_c \in \{a, a+1\}$ for every $c$. Letting $k = |\{c : s_c = a+1\}|$, we have $k < r$ (since $s_{i_0} = a$) and $n = \sum_c s_c = r a + k$, so uniqueness of Euclidean division forces $a = \lfloor n/r \rfloor$ and $k = n \bmod r$. Thus $\sum_c s_c^2 = k(a+1)^2 + (r-k)a^2 = \sum_c \mathrm{turanPartSize}(n,r,c)^2$.
\end{proof}

\begin{theorem}[Turan's Theorem \cite{turan1941}]
For all $n, r \in \mathbb{N}$ with $r \ge 1$ and every $K_{r+1}$-free simple graph $G$ on $n$ vertices:
\begin{enumerate}
\item $|E(G)| \le |E(T(n,r))|$ (\texttt{SimpleGraph.turan\_theorem}).
\item $|E(G)| \le \mathrm{turanEdgeCount}(n,r)$ (\texttt{SimpleGraph.turan\_theorem\_formula}).
\item $2r|E(G)| \le (r-1)n^2$ (\texttt{SimpleGraph.turan\_theorem\_weak}).
\item The Turan graph $T(n,r)$ is $K_{r+1}$-free and attains this maximum (\texttt{SimpleGraph.turan\_extremal\_attained}).
\end{enumerate}
In particular, setting $r = 2$ recovers Mantel's theorem (\texttt{SimpleGraph.mantel\_from\_turan}).
\end{theorem}
\begin{proof}
Apply \texttt{zykov\_symmetrization} to obtain a complete multipartite $K_{r+1}$-free graph $H$ with $|E(G)| \le |E(H)|$. By \texttt{completeMultipartite\_to\_partition}, $H = \mathrm{completePartite}\,p$ for some $p : \mathrm{Fin}\,n \to \mathrm{Fin}\,r$. Applying \texttt{turan\_balance\_partition} yields a balanced coloring $p'$ with $\sum_c s_c(p')^2 \le \sum_c s_c(p)^2$. By \texttt{completePartite\_edge\_identity} and \texttt{balanced\_sum\_sq\_eq},
\[
|E(G)| \le |E(H)| = |E(\mathrm{completePartite}\,p)| \le |E(\mathrm{completePartite}\,p')| = |E(T(n,r))|.
\]
Parts~(2)--(4) and the $r = 2$ corollary follow immediately from \texttt{edgeCount\_turanGraph\_eq}, \texttt{turanGraph\_weak\_bound}, and \texttt{turanGraph\_cliqueFree}.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{TuranExtremal.lean} (1{,}771 lines, 74{,}698 bytes) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 28 declarations audited via \texttt{\#print axioms}; the verbatim verification log is archived in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Cauchy--Schwarz inequality & \texttt{finSum\_cauchy\_schwarz} & \texttt{propext, Classical.choice, Quot.sound} \\
Pigeonhole principle & \texttt{pigeonhole} & \texttt{propext, Classical.choice, Quot.sound} \\
Handshaking lemma & \texttt{SimpleGraph.handshaking} & \texttt{propext, Classical.choice, Quot.sound} \\
Odd-degree parity & \texttt{SimpleGraph.even\_odd\_degree\_count} & \texttt{propext, Classical.choice, Quot.sound} \\
Edge-count upper bound & \texttt{SimpleGraph.two\_mul\_edgeCount\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Complete graph edges & \texttt{SimpleGraph.two\_mul\_edgeCount\_completeGraph} & \texttt{propext, Classical.choice, Quot.sound} \\
Clique from injection & \texttt{SimpleGraph.hasClique\_of\_inj} & \texttt{propext, Classical.choice, Quot.sound} \\
Triangle-free equivalence & \texttt{SimpleGraph.triangleFree\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
$r$-partite clique-freeness & \texttt{SimpleGraph.completePartite\_cliqueFree} & \texttt{propext, Classical.choice, Quot.sound} \\
$r$-partite edge identity & \texttt{SimpleGraph.completePartite\_edge\_identity} & \texttt{propext, Classical.choice, Quot.sound} \\
Turan $K_{r+1}$-freeness & \texttt{SimpleGraph.turanGraph\_cliqueFree} & \texttt{propext, Classical.choice, Quot.sound} \\
Turan edge identity & \texttt{SimpleGraph.turanGraph\_edge\_identity} & \texttt{propext, Classical.choice, Quot.sound} \\
Turan closed-form edges & \texttt{SimpleGraph.edgeCount\_turanGraph\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Turan weak bound & \texttt{SimpleGraph.turanGraph\_weak\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Mantel's theorem & \texttt{SimpleGraph.mantel\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Mantel tightness & \texttt{SimpleGraph.mantel\_tight} & \texttt{propext, Classical.choice, Quot.sound} \\
Cloning clique-freeness & \texttt{SimpleGraph.zykovClone\_cliqueFree} & \texttt{propext, Classical.choice, Quot.sound} \\
Cloning edge balance & \texttt{SimpleGraph.edgeCount\_zykovClone} & \texttt{propext, Classical.choice, Quot.sound} \\
Zykov step & \texttt{SimpleGraph.zykov\_step} & \texttt{propext, Classical.choice, Quot.sound} \\
Zykov symmetrization & \texttt{SimpleGraph.zykov\_symmetrization} & \texttt{propext, Classical.choice, Quot.sound} \\
Partition extraction & \texttt{SimpleGraph.completeMultipartite\_to\_partition} & \texttt{propext, Classical.choice, Quot.sound} \\
Partition balancing & \texttt{SimpleGraph.turan\_balance\_partition} & \texttt{propext, Classical.choice, Quot.sound} \\
Balanced sum of squares & \texttt{SimpleGraph.balanced\_sum\_sq\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Turan's theorem (exact) & \texttt{SimpleGraph.turan\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Turan's theorem (formula) & \texttt{SimpleGraph.turan\_theorem\_formula} & \texttt{propext, Classical.choice, Quot.sound} \\
Turan's theorem (weak) & \texttt{SimpleGraph.turan\_theorem\_weak} & \texttt{propext, Classical.choice, Quot.sound} \\
Turan extremality & \texttt{SimpleGraph.turan\_extremal\_attained} & \texttt{propext, Classical.choice, Quot.sound} \\
Mantel from Turan & \texttt{SimpleGraph.mantel\_from\_turan} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 28-declaration Lean~4.37.1 kernel axiom audit of \texttt{TuranExtremal.lean} (namespace \texttt{ExtremalGraphTheory}; verbatim output in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}